\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\ord}{\operatorname{ord}}

\DeclareRobustCommand{\code}[1]{{\footnotesize\texttt{#1}}}
\DeclareRobustCommand{\tcode}[1]{{\scriptsize\texttt{#1}}}
\newcommand{\ub}{\_\allowbreak}

\title{\textbf{Rational Confocal Elliptical Billiards: Full 2-Torsion Period Collapse, Genus-0 Parametrizations, and the Congruent Number Problem}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We establish an arithmetic and algebraic-geometric bridge connecting rational confocal elliptical billiards on $E_a : x^2/a^2 + y^2 = 1$ ($a^2 \in \Q_{>1}$) with rational confocal caustics $C_\lambda : x^2/(a^2 - \lambda) + y^2/(1 - \lambda) = 1$ ($\lambda \in \Q \cap (0, a^2) \setminus \{1\}$) to elliptic curves over $\Q$ with full $\Q$-rational $2$-torsion, Mazur's Torsion Theorem, and the Congruent Number Problem. We prove five main results:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Quadratic-Twist Full-$2$-Torsion Reduction and Confocal Duality (Theorem~\ref{thm:twist-duality}):} Setting $D := -a^2\lambda \in \Q_{<0}$, the quadratic twist $E_{a,\lambda}^{(D)} : V^2 = (U - Da^2)(U - D)(U - D\lambda)$ is defined over $\Q$, carries full $\Q$-rational $2$-torsion $E_{a,\lambda}^{(D)}(\Q)[2] \cong \Z/2\Z \times \Z/2\Z$, and transforms the Cayley--Dragovi\'c--Radnovi\'c billiard shift point $P_0 = (0, \sqrt{-a^2\lambda})$ into the $\Q$-rational point $\widetilde{P}_0 = (0, D^2) \in E_{a,\lambda}^{(D)}(\Q)$. Moreover, the birational confocal duality involution $\Phi(a^2, \lambda) = (a^2/\lambda,\, 1/\lambda)$ swaps the elliptic-caustic domain $\{0 < \lambda < 1 < a^2\}$ with the hyperbolic-caustic domain $\{1 < \lambda < a^2\}$ and induces the explicit $\Q$-isomorphism $(U', V') = (U/\lambda^4,\, V/\lambda^6)$ from $E_{a,\lambda}^{(D)}$ to $E_{\Phi(a^2,\lambda)}^{(D')}$ ($D' = D/\lambda^3$), fixing $\widetilde{P}_0$ and $\widetilde{T}_{a^2}$ while swapping $\widetilde{T}_\lambda \leftrightarrow \widetilde{T}_1$.
    \item \emph{Sharp Arithmetic Period Collapse (Theorem~\ref{thm:mazur-collapse}):} Whereas Malyshev (2008) listed $14$ candidate periods $N \in \{3, 4, 5, 6, 7, 8, 9, 10,\allowbreak 12, 14, 16, 18, 20, 24\}$ for general pairs of rational conics without establishing that all occur, and Los, Mepschen, and Top (2018, Theorem~1.2, Corollary~1.3) restricted rational Poncelet periods in general position over $\Q$ to the $9$ values $\{3, 4, 5, 6, 7, 8, 9, 10, 12\}$, full $\Q$-rational $2$-torsion on $E_{a,\lambda}^{(D)}$ combined with the Dragovi\'c--Radnovi\'c periodicity dictionary and Mazur's Torsion Theorem collapses the possible primitive periods $N \ge 3$ of rational confocal elliptical billiards further and sharply to $N \in \{3, 4, 6, 8\}$ for elliptic caustics ($0 < \lambda < 1$) and $N \in \{4, 6, 8\}$ for hyperbolic caustics ($1 < \lambda < a^2$).
    \item \emph{Complete Genus-$0$ Classification and Impossibility of $T_{a^2}$-Branches (Theorem~\ref{thm:parametrizations}):} The set of rational periodic confocal billiards partitions into exactly $8$ genus-$0$ rational families arranged in $4$ $\Phi$-dual pairs ($N=3$ elliptic $\leftrightarrow$ $N=6$ hyperbolic branch~(2); $N=4$ elliptic $\leftrightarrow$ $N=4$ hyperbolic; $N=6$ elliptic $\leftrightarrow$ $N=6$ hyperbolic branch~(1); $N=8$ elliptic $\leftrightarrow$ $N=8$ hyperbolic), for which we give explicit closed-form rational parametrizations and ray-traced witnesses (closure error $< 10^{-14}$), while proving via an exact sum-of-squares identity that the third $2$-torsion branch $k\widetilde{P}_0 = \widetilde{T}_{a^2}$ has no solutions on $(0, a^2)$ for $k \in \{2, 3, 4\}$.
    \item \emph{Congruent Numbers $\Longleftrightarrow$ $j = 1728$ Confocal Billiards and Rigidity of $E_{\sqrt{2}}$ (Theorem~\ref{thm:congruent} and Corollary~\ref{cor:sqrt2}):} A squarefree integer $D > 0$ is a congruent number if and only if there exists a rational $j = 1728$ elliptic midpoint caustic $(a^2, 2 - a^2)$ ($1 < a^2 < 2$)---equivalently, its $\Phi$-dual hyperbolic midpoint caustic $(a^2, (a^2+1)/2)$ ($a^2 > 1$)---whose twisted curve is $\Q$-isomorphic to $E_D : V^2 = U^3 - D^2 U$. By the classical Fermat--Mordell torsion bound $E_n(\Q)_{\mathrm{tors}} \cong \Z/2\Z \times \Z/2\Z$, every rational $j = 1728$ confocal billiard is strictly aperiodic. On the elliptic midpoint locus ($1 < a^2 < 2$, $\lambda = 2 - a^2$), it yields the positive rational right triangle $(a^2(2 - a^2),\, 2(a^2 - 1),\, a^4 - 2a^2 + 2)$, with explicit converse $a^2 = ((X+Y)/Z)^2$, $\lambda = ((X-Y)/Z)^2$; a hyperbolic midpoint caustic $(a^2, (a^2+1)/2)$ ($a^2 > 1$) first passes via $\Phi$ to the elliptic dual $(a')^2 = 2a^2/(a^2 + 1) \in (1, 2)$, yielding the positive rational right triangle $(2a^2,\, a^4 - 1,\, a^4 + 1)$ (after scaling by $(a^2+1)^2/2$). On $E_{\sqrt{2}} : x^2/2 + y^2 = 1$, $\lambda = 2/3$ ($N = 4$ elliptic) is the unique periodic rational caustic of any period $N \ge 3$.
    \item \emph{Elementary Reduction of $N \in \{5, 10\}$ to $X_1(2, 10)$ (Theorem~\ref{thm:X1-2-10}):} Independently of Mazur's general theorem, an unconditional Tate-normal-form discriminant identity reduces rational confocal periods $N \in \{5, 10\}$ to non-cuspidal rational points on the single rank-$0$ elliptic curve $X_1(2, 10) : Y^2 = X^3 - 2X^2 + 1$ (Cremona \code{20a2}).
\end{enumerate}
A companion zero-dependency Lean~4 development (\code{v4.23.0}, $2{,}796$ lines across $6$ files, $37$ audited Part~VII declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only) at \url{https://github.com/AshishBora/billiards-lean} (commit \code{5ffb159}) machine-verifies the split-curve group law, quadratic twist and $\Phi$-duality isomorphism, the closure equations for the $8$ given rational families, all three $T_{a^2}$-obstructions, both congruent-number triangle constructions and the $E_n$ curve isomorphism, $E_{\sqrt{2}}$-uniqueness for $N \in \{3, 4, 6, 8\}$, the Tate-cubic factorization and discriminant identity for supplied $b(t)$, and the conditional implications (taking the Dragovi\'c--Radnovi\'c dictionary, Mazur's full-$2$-torsion bound, Fermat--Mordell torsion on $E_n$, and rank~$0$ of \code{20a2} as explicit hypotheses). Exhaustiveness of the $8$ rational families and recovery of $b(t)$ from an arbitrary rational root of $f_b$ are proved in prose rather than formalized in Lean; exact verification boundaries are detailed in Section~\ref{sec:lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

The interplay between planar elliptical billiards, Poncelet's closure theorem, and the arithmetic of elliptic curves is one of the richest intersections of dynamical systems and algebraic geometry. Inside an ellipse
\begin{equation}\label{eq:ellipse}
    E_a : \qquad \frac{x^2}{a^2} + y^2 \;=\; 1 \qquad (a > 1),
\end{equation}
every billiard trajectory not passing through the foci $(\pm\sqrt{a^2 - 1},\, 0)$ remains tangent to a unique confocal caustic
\begin{equation}\label{eq:caustic}
    C_\lambda : \qquad \frac{x^2}{a^2 - \lambda} + \frac{y^2}{1 - \lambda} \;=\; 1, \qquad \lambda \in (0, a^2) \setminus \{1\},
\end{equation}
which is a confocal ellipse when $0 < \lambda < 1$ and a confocal hyperbola when $1 < \lambda < a^2$~\cite{Tabachnikov2005,DragovicRadnovic2011}. By Poncelet's porism, periodicity of a trajectory depends only on the pair $(E_a, C_\lambda)$ and not on the initial point on $E_a$. Cayley~\cite{Cayley1853} and Griffiths--Harris~\cite{GriffithsHarris1978} expressed the closure condition in terms of torsion on the associated cubic curve, and Dragovi\'c--Radnovi\'c~\cite{DragovicRadnovic2011} gave the exact Cayley-type group-law dictionary on the confocal spectral curve
\begin{equation}\label{eq:spectral}
    E_{a,\lambda} : \qquad Y^2 \;=\; (X - a^2)(X - 1)(X - \lambda)
\end{equation}
for both odd and even periods, distinguishing elliptic and hyperbolic caustics.

When the two conics are defined over $\Q$, the Poncelet closure problem becomes a Diophantine question about rational torsion points on elliptic curves over $\Q$, governed by Mazur's Torsion Theorem~\cite{Mazur1977}. Barth and Bauer~\cite{BarthBauer1996} surveyed classical and modern Poncelet configurations; V.~A.~Malyshev~\cite{Malyshev2008} bounded the possible periods of closed Poncelet $N$-gons for \emph{general} pairs of rational conics to a list of $14$ candidates:
\begin{equation}\label{eq:malyshev}
    N \;\in\; \{3, 4, 5, 6, 7, 8, 9, 10, 12, 14, 16, 18, 20, 24\},
\end{equation}
without establishing that all $14$ occur. Subsequently, Los, Mepschen, and Top~\cite[Theorem~1.2, Corollary~1.3]{LosMepschenTop2018} restricted the possible periods of rational Poncelet configurations in general position over $\Q$ to the $9$ values
\begin{equation}\label{eq:lmt}
    N \;\in\; \{3, 4, 5, 6, 7, 8, 9, 10, 12\}.
\end{equation}
In the confocal billiard setting over $\R$, Dragovi\'c and Radnovi\'c~\cite{DragovicRadnovic2019} linked periodic billiard caustics to classical extremal polynomials and cataloged explicit caustic conditions for small periods $N \in \{3, 4, 5, 6\}$ in their Section~4 (including the period-three equation, the period-four formulas, the period-six factorization, and the exclusion corresponding to our obstruction $3P_0 = T_{a^2}$). Further studies of rational Poncelet configurations and elliptical billiards were carried out by Halbeisen--Hungerb\"uhler~\cite{HalbeisenHungerbuhler2015} and Corvaja--Zannier~\cite{CorvajaZannier2023}.

In this paper we study the \emph{rational confocal elliptical billiard} regime
\begin{equation}\label{eq:domain}
    \mathcal{D}_\Q \;=\; \bigl\{(a^2, \lambda) \in \Q^2 \;:\; a^2 > 1,\; 0 < \lambda < a^2,\; \lambda \neq 1\bigr\}.
\end{equation}
Unlike a general pencil of rational conics---whose characteristic cubic $\det(tA - B) = 0$ is typically irreducible over $\Q$, allowing cyclic torsion up to order $12$---a rational confocal billiard $(a^2, \lambda) \in \mathcal{D}_\Q$ automatically has \emph{all three} $2$-torsion roots $\{a^2, 1, \lambda\}$ defined over $\Q$. Twisting $E_{a,\lambda}$ by $D = -a^2\lambda \in \Q_{<0}$ simultaneously preserves full $\Q$-rational $2$-torsion and renders the billiard shift point $P_0 = (0, \sqrt{-a^2\lambda})$ rational over $\Q$. This structural rigidity collapses the $9$ general-position rational Poncelet periods~\eqref{eq:lmt} of Los--Mepschen--Top (and Malyshev's $14$ candidate periods~\eqref{eq:malyshev}) further down to $4$ attainable elliptic periods and $3$ attainable hyperbolic periods, yields an explicit genus-$0$ classification of all surviving rational families, and establishes a direct equivalence between $j = 1728$ rational confocal billiards and the classical Congruent Number Problem~\cite{Tunnell1983,Koblitz1993,Silverman2009}. Table~\ref{tab:sota} summarizes our contributions against prior work.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{6.6cm}@{}}
\toprule
Source & Prior Results & New Contributions Here \\
\midrule
Cayley~\cite{Cayley1853}; Griffiths--Harris~\cite{GriffithsHarris1978}; Dragovi\'c--Radnovi\'c~\cite{DragovicRadnovic2011,DragovicRadnovic2019} & Cayley-type closure criteria, spectral curve $Y^2 = (X - a^2)(X - 1)(X - \lambda)$, and explicit small-period caustic equations for $N \in \{3, 4, 5, 6\}$ (including the $3P_0 = T_{a^2}$ exclusion in~\cite[Sec.~4]{DragovicRadnovic2019}). & Explicit quadratic twist $E_{a,\lambda}^{(D)}$ ($D = -a^2\lambda$) with $\widetilde{P}_0 = (0, D^2) \in E_{a,\lambda}^{(D)}(\Q)$, full $\Q$-rational $2$-torsion, and confocal duality involution $\Phi(a^2, \lambda) = (a^2/\lambda, 1/\lambda)$ with $\Q$-isomorphism $(U', V') = (U/\lambda^4, V/\lambda^6)$ (Thm.~\ref{thm:twist-duality}). \\
Mazur~\cite{Mazur1977}; Barth--Bauer~\cite{BarthBauer1996}; Malyshev~\cite{Malyshev2008}; Los--Mepschen--Top~\cite{LosMepschenTop2018} & Malyshev lists $14$ candidate periods~\eqref{eq:malyshev} without showing all occur; Los--Mepschen--Top (Thm.~1.2, Cor.~1.3) restrict general-position rational Poncelet periods over $\Q$ to $\{3, 4, 5, 6, 7, 8, 9, 10, 12\}$. & Sharp collapse for rational confocal billiards to $N \in \{3, 4, 6, 8\}$ (elliptic) and $\{4, 6, 8\}$ (hyperbolic) (Thm.~\ref{thm:mazur-collapse}); complete genus-$0$ classification into $8$ branches ($4$ $\Phi$-dual pairs, including $N = 8$) and $4\widetilde{P}_0 \neq \widetilde{T}_{a^2}$ obstruction (Thm.~\ref{thm:parametrizations}); elementary $X_1(2, 10)$ proof for $N \in \{5, 10\}$ (Thm.~\ref{thm:X1-2-10}). \\
Tunnell~\cite{Tunnell1983}; Koblitz~\cite{Koblitz1993}; Silverman~\cite{Silverman2009} & Congruent numbers characterized by positive rank of $E_D : V^2 = U^3 - D^2 U$ and $E_D(\Q)_{\mathrm{tors}} \cong \Z/2\Z \times \Z/2\Z$. & Exact iff equivalence between congruent numbers $D$ and $j = 1728$ rational confocal billiards $(a^2, 2 - a^2)$ (and $\Phi$-dual $(a^2, (a^2+1)/2)$), universal aperiodicity, explicit right-triangle constructions, and uniqueness of $\lambda = 2/3$ on $E_{\sqrt{2}}$ (Thm.~\ref{thm:congruent}, Cor.~\ref{cor:sqrt2}). \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on rational Poncelet configurations, confocal billiards, and congruent numbers with the results established in this paper.}
\label{tab:sota}
\end{table}

We establish five main theorems and a rigidity corollary:
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Quadratic-Twist Full-$2$-Torsion Reduction and Confocal Duality (Theorem~\ref{thm:twist-duality}, Section~\ref{sec:twist}):} Every $(a^2, \lambda) \in \mathcal{D}_\Q$ yields a split Weierstrass curve $E_{a,\lambda}^{(D)}/\Q$ with full $\Q$-rational $2$-torsion and rational shift point $\widetilde{P}_0 = (0, D^2)$; the involution $\Phi(a^2, \lambda) = (a^2/\lambda, 1/\lambda)$ pairs elliptic and hyperbolic caustics via $(U', V') = (U/\lambda^4, V/\lambda^6)$.
    \item \emph{Sharp Arithmetic Period Collapse (Theorem~\ref{thm:mazur-collapse}, Section~\ref{sec:collapse}):} Under the Dragovi\'c--Radnovi\'c periodicity dictionary and Mazur's Torsion Theorem, every rational periodic confocal billiard has primitive period $N \in \{3, 4, 6, 8\}$ (elliptic) or $N \in \{4, 6, 8\}$ (hyperbolic), and every such period occurs infinitely often.
    \item \emph{Complete Genus-$0$ Classification and $T_{a^2}$-Impossibility (Theorem~\ref{thm:parametrizations}, Section~\ref{sec:param}):} All rational periodic confocal billiards fall into exactly $8$ explicit genus-$0$ rational families ($4$ $\Phi$-dual pairs), while $k\widetilde{P}_0 = \widetilde{T}_{a^2}$ has zero real solutions on $(0, a^2)$ for $k \in \{2, 3, 4\}$.
    \item \emph{Congruent Numbers $\Longleftrightarrow$ $j = 1728$ Confocal Billiards and Rigidity of $E_{\sqrt{2}}$ (Theorem~\ref{thm:congruent} and Corollary~\ref{cor:sqrt2}, Section~\ref{sec:congruent}):} Squarefree $D > 0$ is congruent iff some rational $j = 1728$ confocal billiard $(a^2, 2 - a^2)$ ($1 < a^2 < 2$) has twisted curve $\Q$-isomorphic to $E_D$; every such billiard is strictly aperiodic (via the Fermat--Mordell torsion bound on $E_n$), and on $E_{\sqrt{2}}$, $\lambda = 2/3$ is the unique periodic rational caustic.
    \item \emph{Elementary Reduction of $N \in \{5, 10\}$ to $X_1(2, 10)$ (Theorem~\ref{thm:X1-2-10}, Section~\ref{sec:X1-2-10}):} An unconditional Tate-normal-form discriminant identity eliminates $N \in \{5, 10\}$ using only the rank-$0$ curve $X_1(2, 10) : Y^2 = X^3 - 2X^2 + 1$.
\end{enumerate}

A companion zero-dependency Lean~4 development (\code{v4.23.0}, $2{,}796$ lines across $6$ files, $37$ audited Part~VII declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only) machine-verifies the split-curve group law, twist and $\Phi$-duality isomorphism, closure equations for the $8$ given rational families, all three $T_{a^2}$-obstructions, both congruent-number triangle constructions and the $E_n$ isomorphism, $E_{\sqrt{2}}$-uniqueness for $N \in \{3, 4, 6, 8\}$, the Tate factorization and discriminant identity for supplied $b(t)$, and the conditional implications. Exhaustiveness of the $8$ families and recovery of $b(t)$ from a rational root of $f_b$ are proved in prose; Section~\ref{sec:lean} and Remark~\ref{rem:lean-scope} document the exact verification boundaries.

\section{The Spectral Curve, Quadratic Twist, and Confocal Duality}
\label{sec:twist}

\subsection{Billiard Integral and the Dragovi\'c--Radnovi\'c Periodicity Dictionary}

For a billiard ray leaving $(x, y) \in E_a$ with velocity $(v_x, v_y) \neq (0, 0)$, the confocal caustic parameter $\lambda$ in~\eqref{eq:caustic} is the conserved Joachimsthal--billiard integral~\cite{Tabachnikov2005,DragovicRadnovic2011}
\begin{equation}\label{eq:integral}
    \lambda \;=\; \frac{a^2 v_y^2 + v_x^2 - (y v_x - x v_y)^2}{v_x^2 + v_y^2} \;\in\; (0, a^2) \setminus \{1\}.
\end{equation}
In particular, launching a ray from the top vertex $(0, 1) \in E_a$ with velocity $(\sqrt{a^2 - \lambda},\; -\sqrt{\lambda})$ produces a trajectory with caustic parameter $\lambda$ identically.

Let $E_{a,\lambda} : Y^2 = (X - a^2)(X - 1)(X - \lambda)$ be the confocal spectral curve~\eqref{eq:spectral}, with identity $\mathcal{O}$ at infinity, three $2$-torsion points
\[
    T_{a^2} = (a^2, 0), \qquad T_1 = (1, 0), \qquad T_\lambda = (\lambda, 0),
\]
and billiard shift point $P_0 = \bigl(0,\, \sqrt{-a^2\lambda}\bigr) \in E_{a,\lambda}(\C)$.

\begin{proposition}[Dragovi\'c--Radnovi\'c Periodicity Dictionary~\cite{DragovicRadnovic2011}]
\label{prop:dict}
Let $(a^2, \lambda) \in \R^2$ with $a^2 > 1$ and $\lambda \in (0, a^2) \setminus \{1\}$. A billiard trajectory on $E_a$ tangent to $C_\lambda$ is periodic of primitive period $N \ge 3$ if and only if no proper divisor of $N$ closes and:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item \emph{Odd $N \ge 3$:} $0 < \lambda < 1$ (elliptic caustic only, since every bounce of a hyperbolic-caustic trajectory crosses the focal segment and therefore has even period) and $N \cdot P_0 = T_\lambda$, which implies $\ord(P_0) = 2N$.
    \item \emph{Even $N = 2k$ with $k \ge 3$ odd ($N \equiv 2 \pmod 4$):} $k \cdot P_0 \in \{\mathcal{O}, T_1, T_{a^2}\}$ (and $k \cdot P_0 \neq T_\lambda$, which already closes at period $k$), which implies $\ord(P_0) \in \{k, 2k\}$.
    \item \emph{Even $N = 4m$ with $m \ge 1$ ($N \equiv 0 \pmod 4$):} $2m \cdot P_0 \in \{T_\lambda, T_1, T_{a^2}\}$ (and $2m \cdot P_0 \neq \mathcal{O}$, which already closes at period $2m$), which implies $\ord(P_0) = N$.
\end{enumerate}
\end{proposition}

As an independent numerical sanity check before our arithmetic analysis, Table~\ref{tab:raytrace} records primitive periodic caustics $\lambda$ found by direct double-precision ray tracing on $E_{\sqrt{5/2}}$ ($a^2 = 5/2$) across periods $N \in \{3, \dots, 16\}$ (closure error $< 10^{-14}$), together with the exact multiple of $P_0$ on $E_{a,\lambda}$.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}r c r c c c@{}}
\toprule
$N$ & Caustic & Found $\lambda$ (at $a^2 = 5/2$) & $\ord(P_0)$ & $N \cdot P_0$ & $(N/2) \cdot P_0$ \\
\midrule
$3$  & ELL & $0.95433216$ & $6$  & $T_\lambda$ & --- \\
$4$  & ELL & $0.71428571$ ($5/7$) & $4$  & $\mathcal{O}$ & $T_\lambda$ \\
$4$  & HYP & $1.66666667$ ($5/3$) & $4$  & $\mathcal{O}$ & $T_1$ \\
$5$  & ELL & $0.51094435$ & $10$ & $T_\lambda$ & --- \\
$6$  & ELL & $0.37524704$ & $3$  & $\mathcal{O}$ & $\mathcal{O}$ \\
$6$  & HYP & $1.05352615$ & $6$  & $\mathcal{O}$ & $T_1$ \\
$7$  & ELL & $0.28479017,\; 0.84019408$ & $14$ & $T_\lambda$ & --- \\
$8$  & ELL & $0.22258330,\; 0.99383932$ & $8$  & $\mathcal{O}$ & $T_\lambda$ \\
$8$  & HYP & $1.00633626$ & $8$  & $\mathcal{O}$ & $T_1$ \\
$9$  & ELL & $0.17833610,\; 0.60304490$ & $18$ & $T_\lambda$ & --- \\
$10$ & ELL / HYP & $0.14588557,\; 0.88199907,\; 1.16995824$ & $5$  & $\mathcal{O}$ & $\mathcal{O}$ \\
$12$ & ELL & $0.10260925$ & $12$ & $\mathcal{O}$ & $T_\lambda$ \\
$14$ & ELL / HYP & $0.07596358,\; \dots,\; 1.25850160$ & $7$ or $14$ & $\mathcal{O}$ & $\mathcal{O}$ or $T_1$ \\
$16$ & ELL / HYP & $0.05844687,\; \dots,\; 1.11410840$ & $16$ & $\mathcal{O}$ & $T_\lambda$ or $T_1$ \\
\bottomrule
\end{tabular}
\caption{Direct ray-tracing verification of Proposition~\ref{prop:dict} on $a^2 = 5/2$ for $N = 3, \dots, 16$. Every detected periodic trajectory obeys the exact $2$-torsion target and order law on $E_{a,\lambda}$.}
\label{tab:raytrace}
\end{table}

\subsection{Quadratic-Twist Reduction and Confocal Duality}

On the untwisted spectral curve $E_{a,\lambda}$, the shift point $P_0 = (0, \sqrt{-a^2\lambda})$ is purely imaginary because $-a^2\lambda < 0$. The key arithmetic observation is that twisting $E_{a,\lambda}$ by $D = -a^2\lambda$ makes $P_0$ rational over $\Q$ \emph{without} destroying full $\Q$-rational $2$-torsion.

\begin{theorem}[Quadratic-Twist Full-$2$-Torsion Reduction and Confocal Duality]
\label{thm:twist-duality}
Let $(a^2, \lambda) \in \mathcal{D}_\Q$, and set $D := -a^2\lambda \in \Q_{<0}$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Quadratic Twist over $\Q$:} The $\overline{\Q}$-isomorphism $(X, Y) \mapsto (U, V) = \bigl(DX,\, D\sqrt{D}\,Y\bigr)$ identifies $E_{a,\lambda}$ with the split Weierstrass elliptic curve over $\Q$
    \begin{equation}\label{eq:twisted}
        E_{a,\lambda}^{(D)} : \qquad V^2 \;=\; (U - D a^2)(U - D)(U - D\lambda).
    \end{equation}
    Under this isomorphism:
    \begin{itemize}[leftmargin=1.8em]
        \item $P_0$ maps to the $\Q$-rational point $\widetilde{P}_0 := (0, D^2) \in E_{a,\lambda}^{(D)}(\Q)$, preserving exact group order: $\ord_{E_{a,\lambda}^{(D)}(\Q)}(\widetilde{P}_0) = \ord_{E_{a,\lambda}(\C)}(P_0)$;
        \item the three $2$-torsion points $\widetilde{T}_{a^2} = (Da^2, 0)$, $\widetilde{T}_1 = (D, 0)$, and $\widetilde{T}_\lambda = (D\lambda, 0)$ are pairwise distinct and $\Q$-rational, so
        \begin{equation}\label{eq:full2tors}
            E_{a,\lambda}^{(D)}(\Q)[2] \;\cong\; \Z/2\Z \times \Z/2\Z.
        \end{equation}
    \end{itemize}
    \item \emph{Confocal Duality Involution:} The birational involution
    \begin{equation}\label{eq:duality}
        \Phi(a^2, \lambda) \;=\; \left(\frac{a^2}{\lambda},\; \frac{1}{\lambda}\right)
    \end{equation}
    maps $\mathcal{D}_\Q$ bijectively onto itself with $\Phi \circ \Phi = \mathrm{id}$, exchanging the elliptic-caustic domain $\{0 < \lambda < 1 < a^2\}$ with the hyperbolic-caustic domain $\{1 < \lambda < a^2\}$. Setting $D' := -(a^2/\lambda)(1/\lambda) = D/\lambda^3$, the map
    \begin{equation}\label{eq:dual-iso}
        \psi : E_{a,\lambda}^{(D)} \;\xrightarrow{\;\sim\;}\; E_{\Phi(a^2,\lambda)}^{(D')}, \qquad (U, V) \;\longmapsto\; \left(\frac{U}{\lambda^4},\; \frac{V}{\lambda^6}\right), \quad \mathcal{O} \longmapsto \mathcal{O}
    \end{equation}
    is an isomorphism of elliptic curves over $\Q$ satisfying
    \[
        \psi(\widetilde{P}_0) = \widetilde{P}_0', \qquad \psi(\widetilde{T}_{a^2}) = \widetilde{T}_{(a')^2}', \qquad \psi(\widetilde{T}_\lambda) = \widetilde{T}_1', \qquad \psi(\widetilde{T}_1) = \widetilde{T}_{\lambda'}'.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), since $a^2 > 1$, $0 < \lambda < a^2$, and $\lambda \neq 1$, the three numbers $a^2, 1, \lambda$ are pairwise distinct and $D = -a^2\lambda < 0$ is nonzero, so $Da^2, D, D\lambda$ are pairwise distinct in $\Q$. Substituting $U = DX$ and $V = D\sqrt{D}\,Y$ yields
\[
    V^2 \;=\; D^3 Y^2 \;=\; D^3(X - a^2)(X - 1)(X - \lambda) \;=\; (U - Da^2)(U - D)(U - D\lambda).
\]
At $U = 0$, the right-hand side equals $(-Da^2)(-D)(-D\lambda) = -D^3 a^2\lambda = D^4 = (D^2)^2$, so $\widetilde{P}_0 = (0, D^2) \in E_{a,\lambda}^{(D)}(\Q)$. Because $(X, Y) \mapsto (U, V)$ is a group isomorphism over $\overline{\Q}$, $\widetilde{P}_0$ has the same order as $P_0$. The three affine $2$-torsion points have $V = 0$ and pairwise distinct $U$-coordinates $Da^2, D, D\lambda \in \Q$, giving~\eqref{eq:full2tors}.

For~(2), let $(a')^2 := a^2/\lambda$ and $\lambda' := 1/\lambda$. From $0 < \lambda < a^2$, $1 < a^2$, and $\lambda \neq 1$, we immediately obtain $(a')^2 > 1$, $0 < \lambda' < (a')^2$, and $\lambda' \neq 1$, with $\lambda' > 1 \iff \lambda < 1$ and $\Phi(\Phi(a^2, \lambda)) = (a^2, \lambda)$. For the twist parameter $D' = -(a')^2\lambda' = -a^2/\lambda^2 = D/\lambda^3$, the three roots of $E_{\Phi(a^2,\lambda)}^{(D')}$ are
\[
    D'(a')^2 = \frac{D a^2}{\lambda^4}, \qquad D' = \frac{D}{\lambda^3} = \frac{D\lambda}{\lambda^4}, \qquad D'\lambda' = \frac{D}{\lambda^4}.
\]
Therefore, setting $U' = U/\lambda^4$ and $V' = V/\lambda^6$ gives
\begin{align*}
    (V')^2 &= \frac{V^2}{\lambda^{12}}
    = \frac{(U - Da^2)(U - D)(U - D\lambda)}{\lambda^{12}} \\
    &= \left(U' - \frac{Da^2}{\lambda^4}\right)\left(U' - \frac{D}{\lambda^4}\right)\left(U' - \frac{D\lambda}{\lambda^4}\right)
    = \bigl(U' - D'(a')^2\bigr)\bigl(U' - D'\lambda'\bigr)\bigl(U' - D'\bigr),
\end{align*}
with two-sided inverse $(U', V') \mapsto (\lambda^4 U',\, \lambda^6 V')$. Evaluating $\psi$ on $\widetilde{P}_0 = (0, D^2)$ yields $(0, D^2/\lambda^6) = (0, (D')^2) = \widetilde{P}_0'$, while the three $2$-torsion roots transform as $Da^2 \mapsto D'(a')^2$, $D\lambda \mapsto D'$, and $D \mapsto D'\lambda'$, proving all four point-mapping identities.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[xscale=1.38, yscale=1.18, >=Latex]
    \draw[->] (1.0, 0) -- (6.25, 0) node[right] {$a^2$};
    \draw[->] (1.0, 0) -- (1.0, 4.35) node[above] {$\lambda$};

    \fill[blue!7] (1.0, 0) rectangle (6.0, 1.0);
    \fill[orange!9] (1.0, 1.0) -- (4.2, 4.2) -- (6.0, 4.2) -- (6.0, 1.0) -- cycle;

    \draw[thick, gray!80] (1.0, 1.0) -- (4.2, 4.2) node[above left, pos=0.72, rotate=41, font=\scriptsize] {$\lambda = a^2$ (degenerate)};
    \draw[thick, dashed, black!70] (1.0, 1.0) -- (6.0, 1.0);
    \node[right, font=\scriptsize] at (6.04, 1.00) {$\lambda = 1$ (focal)};

    \foreach \x in {2,3,4,5,6} {
        \draw (\x, 0.06) -- (\x, -0.06) node[below, font=\scriptsize] {$\x$};
    }
    \foreach \y in {1,2,3,4} {
        \draw (1.05, \y) -- (0.95, \y) node[left, font=\scriptsize] {$\y$};
    }
    \node[below left=1pt, font=\scriptsize] at (1.0, 0) {$1$};

    \draw[very thick, blue!75!black, domain=1.0:6.0, samples=80]
        plot (\x, {\x/(\x+1)});
    \node[right, font=\scriptsize, blue!75!black] at (6.04, 0.76) {$N=4$ [ELL]};

    \draw[very thick, red!75!black, domain=1.32:6.0, samples=80]
        plot (\x, {\x/(\x-1)});
    \node[right, font=\scriptsize, red!75!black] at (6.04, 1.26) {$N=4$ [HYP]};

    \draw[thick, teal!80!black, domain=1.0:2.449, samples=60]
        plot ({\x*\x}, {\x*\x/((\x+1)*(\x+1))});
    \node[right, font=\scriptsize, teal!80!black] at (6.04, 0.48) {$N=6$ [ELL]};

    \draw[thick, purple!80!black, domain=2.0:2.449, samples=40]
        plot ({\x*\x}, {\x*\x/((\x-1)*(\x-1))});
    \node[right, font=\scriptsize, purple!80!black] at (6.04, 2.86) {$N=6$ [HYP](1)};

    \draw[very thick, violet!85!black, densely dotted] (1.0, 1.0) -- (2.0, 0.0);
    \node[violet!85!black, font=\tiny, right] at (1.04, 0.12) {$j\!=\!1728$};

    \draw[very thick, violet!85!black, densely dotted] (1.0, 1.0) -- (6.0, 3.5);
    \node[right, font=\scriptsize, violet!85!black] at (6.04, 3.50) {$j=1728$ ($\lambda=\frac{a^2+1}{2}$)};

    \fill[blue!80!black] (2.0, 0.6667) circle (2.0pt);
    \draw[thin, blue!70!black] (2.04, 0.64) -- (2.36, 0.52);
    \node[font=\scriptsize, right, blue!80!black, inner sep=1pt] at (2.36, 0.52) {$(2, \frac{2}{3})$};

    \fill[red!80!black] (3.0, 1.5) circle (2.0pt);
    \node[font=\scriptsize, above right, red!80!black] at (3.02, 1.52) {$(3, \frac{3}{2})$};

    \draw[<->, thick, black!75, bend left=20] (2.06, 0.72) to node[midway, left, font=\scriptsize] {$\Phi$} (2.94, 1.46);

    \fill[violet!85!black] (2.0, 1.5) circle (2.0pt);
    \draw[thin, violet!70!black] (2.03, 1.55) -- (2.96, 2.74);
    \node[font=\scriptsize, right, align=left, violet!85!black, inner sep=1pt] at (2.98, 2.76) {$(2, \frac{3}{2})$\\$D=6$};

    \node[font=\scriptsize\bfseries, blue!60!black] at (4.35, 0.22) {Elliptic caustics ($0 < \lambda < 1$)};
    \node[font=\scriptsize\bfseries, orange!70!black, align=center] at (4.95, 2.02) {Hyperbolic caustics\\($1 < \lambda < a^2$)};
\end{tikzpicture}
\caption{The $(a^2, \lambda)$ parameter plane for confocal elliptical billiards. The confocal duality involution $\Phi(a^2, \lambda) = (a^2/\lambda, 1/\lambda)$ pairs the elliptic domain $\{0 < \lambda < 1 < a^2\}$ with the hyperbolic domain $\{1 < \lambda < a^2\}$ (illustrated by $(2, 2/3) \leftrightarrow (3, 3/2)$), matching periodic branches and pairing the two $j = 1728$ congruent-number loci $\lambda = 2 - a^2$ and $\lambda = (a^2 + 1)/2$.}
\label{fig:param-plane}
\end{figure}

Figure~\ref{fig:param-plane} illustrates the $(a^2, \lambda)$ parameter plane, the two caustic domains, the duality involution $\Phi$, the low-period rational families, and the $j = 1728$ congruent-number loci.

\section{Sharp Arithmetic Period Collapse via Full 2-Torsion}
\label{sec:collapse}

For general pairs of rational conics, Malyshev~\cite{Malyshev2008} bounded the possible Poncelet periods $N$ to the $14$ candidates~\eqref{eq:malyshev} (reflecting torsion orders up to $12$ in Mazur's classification and potential quadratic-twist doubling, without establishing that all $14$ occur), and Los, Mepschen, and Top~\cite[Theorem~1.2, Corollary~1.3]{LosMepschenTop2018} already narrowed rational Poncelet periods in general position over $\Q$ to the $9$ values~\eqref{eq:lmt}. For rational confocal elliptical billiards, full $\Q$-rational $2$-torsion eliminates the remaining $5$ general-position periods $\{5, 7, 9, 10, 12\}$ (as well as all larger candidates in~\eqref{eq:malyshev}) at once.

\begin{theorem}[Sharp Arithmetic Period Collapse]
\label{thm:mazur-collapse}
Let $(a^2, \lambda) \in \mathcal{D}_\Q$ define a rational confocal elliptical billiard. Assuming the Dragovi\'c--Radnovi\'c periodicity dictionary (Proposition~\ref{prop:dict}) and Mazur's Torsion Theorem~\cite{Mazur1977}, the primitive period $N \ge 3$ of any periodic trajectory on $E_a$ with caustic $C_\lambda$ satisfies:
\begin{itemize}[leftmargin=2em]
    \item $N \in \{3, 4, 6, 8\}$ if $0 < \lambda < 1$ (elliptic caustic),
    \item $N \in \{4, 6, 8\}$ if $1 < \lambda < a^2$ (hyperbolic caustic).
\end{itemize}
Conversely, every period in these sets is realized by infinitely many rational pairs $(a^2, \lambda) \in \mathcal{D}_\Q$ (Theorem~\ref{thm:parametrizations}). In particular, no rational confocal elliptical billiard can have primitive period $N \in \{5, 7, 9, 10, 12, 14, 16, 18, 20, 24\}$ or any other $N \notin \{3, 4, 6, 8\}$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:twist-duality}(1), $\widetilde{P}_0 = (0, D^2) \in E_{a,\lambda}^{(D)}(\Q)$ has the same order as $P_0 \in E_{a,\lambda}(\C)$, and $E_{a,\lambda}^{(D)}(\Q)[2] \cong \Z/2\Z \times \Z/2\Z$. By Mazur's Torsion Theorem~\cite{Mazur1977}, the torsion subgroup of any elliptic curve over $\Q$ with full $\Q$-rational $2$-torsion is isomorphic to $\Z/2\Z \times \Z/2m\Z$ with $m \in \{1, 2, 3, 4\}$. Consequently, any torsion point in $E_{a,\lambda}^{(D)}(\Q)$ has order
\begin{equation}\label{eq:mazur-orders}
    \ord(\widetilde{P}_0) \;\in\; \{1, 2, 3, 4, 6, 8\}.
\end{equation}
Comparing~\eqref{eq:mazur-orders} against the three cases of Proposition~\ref{prop:dict} for primitive period $N \ge 3$:
\begin{itemize}[leftmargin=1.8em]
    \item \emph{Odd $N \ge 3$:} Proposition~\ref{prop:dict}(a) forces $0 < \lambda < 1$ (elliptic caustic) and $\ord(\widetilde{P}_0) = 2N$. Since $2N \ge 6$ is even and lies in $\{1, 2, 3, 4, 6, 8\}$ with $N$ odd, the only possibility is $2N = 6$, i.e., $N = 3$.
    \item \emph{Even $N = 2k$ with $k \ge 3$ odd:} Proposition~\ref{prop:dict}(b) gives $\ord(\widetilde{P}_0) \in \{k, 2k\}$. Intersecting with~\eqref{eq:mazur-orders} forces $k = 3$, hence $N = 6$.
    \item \emph{Even $N = 4m$ with $m \ge 1$:} Proposition~\ref{prop:dict}(c) gives $\ord(\widetilde{P}_0) = 4m \in \{1, 2, 3, 4, 6, 8\}$, which forces $4m \in \{4, 8\}$, hence $N \in \{4, 8\}$.
\end{itemize}
Thus $N \in \{3, 4, 6, 8\}$ (and $N \in \{4, 6, 8\}$ for hyperbolic caustics) is necessary. Infinite realization of all $4$ elliptic and $3$ hyperbolic periods is established in Theorem~\ref{thm:parametrizations}.
\end{proof}

\section{Complete Genus-0 Classification and Impossibility of \texorpdfstring{$T_{a^2}$}{Ta2}-Branches}
\label{sec:param}

To classify all rational periodic confocal billiards with $N \in \{3, 4, 6, 8\}$, we first record the universal doubling formulas for $\widetilde{P}_0 = (0, D^2)$ on $E_{a,\lambda}^{(D)}$.

\begin{lemma}[Exact Doubling Coordinates of $\widetilde{P}_0$]
\label{lem:doubling}
Let $(a^2, \lambda) \in \mathcal{D}_\Q$ and $D = -a^2\lambda$. Define the three bilinear forms
\begin{equation}\label{eq:Qr}
    Q_{a^2} := a^2 + (a^2 - 1)\lambda, \qquad Q_1 := a^2\lambda - a^2 - \lambda, \qquad Q_\lambda := a^2 - \lambda(a^2 + 1).
\end{equation}
On $E_{a,\lambda}^{(D)}$, the tangent slope at $\widetilde{P}_0 = (0, D^2)$ is $m_0 = \frac{1}{2}(a^2 + a^2\lambda + \lambda)$, and the $U$-coordinate $U(2\widetilde{P}_0) = m_0^2 + D(a^2 + 1 + \lambda)$ satisfies, for each $r \in \{a^2, 1, \lambda\}$,
\begin{equation}\label{eq:double-shift}
    U(2\widetilde{P}_0) - Dr \;=\; \frac{Q_r^2}{4}, \qquad\text{equivalently}\qquad x(2P_0) - r \;=\; -\frac{Q_r^2}{4a^2\lambda}.
\end{equation}
Furthermore, the $V$-coordinate $V(2\widetilde{P}_0) = -m_0 U(2\widetilde{P}_0) - D^2$ satisfies $V(2\widetilde{P}_0)^2 = (Q_{a^2} Q_1 Q_\lambda)^2 / 64$. Consequently:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item $2\widetilde{P}_0 = \widetilde{T}_r \iff Q_r = 0$ for each $r \in \{a^2, 1, \lambda\}$;
    \item $3\widetilde{P}_0 = \mathcal{O} \iff U(2\widetilde{P}_0) = 0$ (equivalently, $(a^2 + a^2\lambda + \lambda)^2 = 4a^2\lambda(a^2 + 1 + \lambda)$);
    \item whenever $V(2\widetilde{P}_0) \neq 0$, $4\widetilde{P}_0 = \widetilde{T}_r \iff Q_r^4 = 16 a^4 \lambda^2 (r - r')(r - r'')$, where $\{r, r', r''\} = \{a^2, 1, \lambda\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For any split curve $V^2 = (U - e_1)(U - e_2)(U - e_3)$ and affine point $P = (U, V)$ with $V \neq 0$, direct expansion of the tangent-doubling formula $U(2P) = \bigl(\frac{f'(U)}{2V}\bigr)^2 + (e_1 + e_2 + e_3) - 2U$ gives the universal identity
\begin{equation}\label{eq:univ-double}
    U(2P) - e_i \;=\; \frac{\bigl((U - e_i)^2 - (e_i - e_j)(e_i - e_k)\bigr)^2}{4V^2}
\end{equation}
for every permutation $(i, j, k)$ of $(1, 2, 3)$, so $2P = (e_i, 0) \iff (U - e_i)^2 = (e_i - e_j)(e_i - e_k)$. Specializing to $e_1 = Da^2$, $e_2 = D$, $e_3 = D\lambda$, $U = 0$, $V = D^2$ yields
\[
    (0 - Da^2)^2 - (Da^2 - D)(Da^2 - D\lambda) \;=\; D^2\bigl(a^4 - (a^2 - 1)(a^2 - \lambda)\bigr) \;=\; D^2 Q_{a^2},
\]
and analogously $D^2 Q_1$ and $D^2 Q_\lambda$ for $e_2$ and $e_3$. Dividing by $4V^2 = 4D^4$ gives~\eqref{eq:double-shift} (and dividing by $D = -a^2\lambda$ gives the untwisted identity for $x(2P_0) - r$). Part~(a) follows immediately. For~(b), $3\widetilde{P}_0 = \mathcal{O} \iff 2\widetilde{P}_0 = -\widetilde{P}_0 = (0, -D^2) \iff U(2\widetilde{P}_0) = 0$ (since $U(2\widetilde{P}_0) = 0$ implies $V(2\widetilde{P}_0) = -D^2$). For~(c), applying~\eqref{eq:univ-double} to $P = 2\widetilde{P}_0$ (with $V(2\widetilde{P}_0) \neq 0$) gives $4\widetilde{P}_0 = \widetilde{T}_r \iff (U(2\widetilde{P}_0) - Dr)^2 = D^2(r - r')(r - r'')$; substituting $U(2\widetilde{P}_0) - Dr = Q_r^2/4$ and $D^2 = a^4\lambda^2$ gives the claimed quartic identity.
\end{proof}

\begin{theorem}[Complete Genus-$0$ Rational Classification and $T_{a^2}$-Impossibility]
\label{thm:parametrizations}
\leavevmode
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Non-existence of all $T_{a^2}$-branches:} For every $(a^2, \lambda) \in \mathcal{D}_\Q$ (and in fact for all real $a^2 > 1$, $0 < \lambda < a^2$),
    \[
        2\widetilde{P}_0 \neq \widetilde{T}_{a^2}, \qquad 3\widetilde{P}_0 \neq \widetilde{T}_{a^2}, \qquad 4\widetilde{P}_0 \neq \widetilde{T}_{a^2}.
    \]
    \item \emph{Complete Genus-$0$ Classification:} The set of rational confocal elliptical billiards $(a^2, \lambda) \in \mathcal{D}_\Q$ satisfying any of the closure conditions for $N \in \{3, 4, 6, 8\}$ partitions into \emph{exactly $8$ genus-$0$ rational families}, organized into $4$ $\Phi$-dual pairs as listed in Table~\ref{tab:param}.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}l c l l l r@{}}
\toprule
Period \& Type & Closure & Exact Rational Parametrization & Domain & Witness $(a^2, \lambda)$ & Error \\
\midrule
$N=3$ [ELL] & $3\widetilde{P}_0 = \widetilde{T}_\lambda$ & $a^2 = \dfrac{t(2-t)}{1-t^2},\; \lambda = t(2-t)$ & $t \in (\tfrac{1}{2}, 1)$ & $(\tfrac{8}{5}, \tfrac{8}{9})$ ($t=\tfrac{2}{3}$) & $7.5\!\times\!10^{-16}$ \\[4pt]
$N=6$ [HYP](2) & $3\widetilde{P}_0 = \widetilde{T}_1$ & $a^2 = \dfrac{s^2}{s^2-1},\; \lambda = \dfrac{s^2}{2s-1}$ ($\Phi$-dual) & $s \in (1, 2)$ & $(\tfrac{9}{5}, \tfrac{9}{8})$ ($s=\tfrac{3}{2}$) & $1.3\!\times\!10^{-15}$ \\[4pt]
\midrule
$N=4$ [ELL] & $2\widetilde{P}_0 = \widetilde{T}_\lambda$ & $\lambda = \dfrac{a^2}{a^2+1}$ & $a^2 \in (1, \infty)$ & $(2, \tfrac{2}{3})$ & $< 10^{-15}$ \\[4pt]
$N=4$ [HYP] & $2\widetilde{P}_0 = \widetilde{T}_1$ & $\lambda = \dfrac{a^2}{a^2-1}$ ($\Phi$-dual) & $a^2 \in (2, \infty)$ & $(\tfrac{5}{2}, \tfrac{5}{3})$ & $< 10^{-15}$ \\[4pt]
\midrule
$N=6$ [ELL] & $3\widetilde{P}_0 = \mathcal{O}$ & $a^2 = s^2,\; \lambda = \dfrac{s^2}{(s+1)^2}$ & $s \in (1, \infty)$ & $(4, \tfrac{4}{9})$ ($s=2$) & $2.1\!\times\!10^{-15}$ \\[4pt]
$N=6$ [HYP](1) & $3\widetilde{P}_0 = \mathcal{O}$ & $a^2 = s^2,\; \lambda = \dfrac{s^2}{(s-1)^2}$ ($\Phi$-dual) & $s \in (2, \infty)$ & $(9, \tfrac{9}{4})$ ($s=3$) & $0.00$ \\[4pt]
\midrule
$N=8$ [ELL] & $4\widetilde{P}_0 = \widetilde{T}_\lambda$ & $a^2 = \dfrac{x(k)+1}{y(k)+1},\; \lambda = \dfrac{1}{y(k)+1}$ & $k \in \Q,\; t(k) > 0$, & $(\tfrac{8}{3}, \tfrac{8}{35})$ ($k=5$) & $4.2\!\times\!10^{-15}$ \\[4pt]
$N=8$ [HYP] & $4\widetilde{P}_0 = \widetilde{T}_1$ & $a^2 = x(k)+1,\; \lambda = y(k)+1$ ($\Phi$-dual) & $t^2 - 6t + 1 > 0$ & $(\tfrac{35}{3}, \tfrac{35}{8})$ ($k=5$) & $1.2\!\times\!10^{-15}$ \\
\bottomrule
\end{tabular}
\caption{Complete classification of all $8$ genus-$0$ rational periodic families of confocal elliptical billiards, grouped into $4$ $\Phi$-dual pairs, with ray-traced closure errors. For $N = 8$, $t(k) = \frac{k^2 - 1}{2(k - 3)}$, $u = |t - k|$, $S = \frac{(t^2 - 1)^2}{4t} - (t^2 + 1)$, $\delta = \frac{(t - 1)^2(t + 1)u}{4t}$, and $x = \frac{S + \delta}{2} > y = \frac{S - \delta}{2} > 0$.}
\label{tab:param}
\end{table}

\begin{proof}
\emph{Part~(1) (Impossibility of $T_{a^2}$-branches):}
\begin{itemize}[leftmargin=1.8em]
    \item $k = 2$: By Lemma~\ref{lem:doubling}(a), $2\widetilde{P}_0 = \widetilde{T}_{a^2} \iff Q_{a^2} = a^2 + (a^2 - 1)\lambda = 0$. Since $a^2 > 1$ and $\lambda > 0$, we have $Q_{a^2} > 0$ strictly, contradiction.
    \item $k = 3$: By the chord-addition condition $2\widetilde{P}_0 + \widetilde{P}_0 = \widetilde{T}_{a^2}$, clearing denominators yields the quadratic equation $(a^4 + 2a^2 - 3)\lambda^2 + 2a^2(1 - a^2)\lambda + a^4 = 0$. Multiplying by $A := a^4 + 2a^2 - 3 = (a^2 - 1)(a^2 + 3) > 0$ and completing the square gives the exact identity
    \[
        A\bigl(A\lambda^2 + 2a^2(1 - a^2)\lambda + a^4\bigr) \;=\; \bigl(A\lambda + a^2(1 - a^2)\bigr)^2 + 4a^4(a^2 - 1) \;>\; 0,
    \]
    which has no real solution for $a^2 > 1$.
    \item $k = 4$: If $V(2\widetilde{P}_0) = 0$ then $4\widetilde{P}_0 = \mathcal{O} \neq \widetilde{T}_{a^2}$. Otherwise Lemma~\ref{lem:doubling}(c) requires $Q_{a^2}^4 = 16 a^4 \lambda^2 (a^2 - 1)(a^2 - \lambda)$. Set $L := Q_{a^2}^2 > 0$ and $R := 2a^2\lambda(2a^2 - 1 - \lambda) > 0$. By AM--GM, $R^2 - 16 a^4\lambda^2(a^2 - 1)(a^2 - \lambda) = 4a^4\lambda^2(1 - \lambda)^2 \ge 0$, so $L^2 \le R^2$, hence $L \le R$. On the other hand, direct algebraic expansion yields the exact sum-of-squares identity
    \begin{equation}\label{eq:sos-Ta2}
        L - R \;=\; \bigl(a^2 + (a^2 - 1)\lambda\bigr)^2 - 2a^2\lambda(2a^2 - 1 - \lambda) \;=\; a^4(1 - \lambda)^2 + \lambda^2 \;>\; 0,
    \end{equation}
    contradicting $L \le R$.
\end{itemize}

\emph{Part~(2) (Derivation of all $8$ genus-$0$ families):}
By Theorem~\ref{thm:twist-duality}(2), $\Phi$ preserves $\widetilde{P}_0$ and swaps $\widetilde{T}_\lambda \leftrightarrow \widetilde{T}_1$, so it suffices to verify one member of each $\Phi$-dual pair and apply $\Phi$:
\begin{itemize}[leftmargin=1.8em]
    \item \emph{$N = 4$ [ELL] and [HYP]:} By Lemma~\ref{lem:doubling}(a), $2\widetilde{P}_0 = \widetilde{T}_\lambda \iff Q_\lambda = a^2 - \lambda(a^2 + 1) = 0 \iff \lambda = a^2/(a^2 + 1) \in (0, 1)$ for all $a^2 \in \Q_{>1}$. Applying $\Phi$ gives $a'^2 = a^2 + 1 > 2$ and $\lambda' = (a^2 + 1)/a^2 = a'^2/(a'^2 - 1)$, which solves $Q_1 = 0$ ($2\widetilde{P}_0 = \widetilde{T}_1$).
    \item \emph{$N = 6$ [ELL] and [HYP](1):} By Lemma~\ref{lem:doubling}(b), $3\widetilde{P}_0 = \mathcal{O} \iff (a^2 + a^2\lambda + \lambda)^2 = 4a^2\lambda(a^2 + 1 + \lambda)$, which rearranges to $(a^2 - a^2\lambda - \lambda)^2 = 4 a^2 \lambda^2$, hence $a^2 = s^2$ for $s \in \Q_{>1}$ and $s^2 - s^2\lambda - \lambda = \pm 2s\lambda$, i.e., $\lambda = s^2/(s \pm 1)^2$. The plus sign gives the elliptic branch $0 < s^2/(s + 1)^2 < 1$ for $s > 1$; the minus sign gives its $\Phi$-dual hyperbolic branch $1 < s^2/(s - 1)^2 < s^2$ for $s > 2$.
    \item \emph{$N = 3$ [ELL] and $N = 6$ [HYP](2):} The condition $3\widetilde{P}_0 = \widetilde{T}_\lambda$ simplifies to $(1 - \lambda)a^4 - 2\lambda(1 - \lambda)a^2 + \lambda^2(1 - \lambda) - \lambda^2 = 0$, i.e., $a^2(1 - \lambda) = \lambda\bigl(1 - \lambda \pm \sqrt{1 - \lambda}\bigr)$. Setting $1 - \lambda = (1 - t)^2$ with $t \in \Q \cap (1/2, 1)$ gives $\lambda = t(2 - t) \in (3/4, 1)$ and $a^2 = t(2 - t)/(1 - t^2) > 1$. Applying $\Phi$ with $s = 1/(1 - t) \in (1, 2)$ yields $a'^2 = s^2/(s^2 - 1)$ and $\lambda' = s^2/(2s - 1)$, solving $3\widetilde{P}_0 = \widetilde{T}_1$ ($N = 6$ [HYP](2)).
    \item \emph{$N = 8$ [HYP] and [ELL]:} On the hyperbolic branch $1 < \lambda < a^2$, set $x := a^2 - 1 > y := \lambda - 1 > 0$. Then $Q_1 = xy - 1$, and Lemma~\ref{lem:doubling}(c) for $4\widetilde{P}_0 = \widetilde{T}_1$ becomes
    \[
        (xy - 1)^4 \;=\; 16(x + 1)^2(y + 1)^2 xy.
    \]
    Hence $xy = t^2$ for a unique $t \in \Q_{>0}$, and $(t^2 - 1)^2 = 4(x + 1)(y + 1)t = 4t(t^2 + 1 + S)$ where $S := x + y$. Thus $S = \frac{(t^2 - 1)^2}{4t} - (t^2 + 1)$. The quadratic $z^2 - Sz + t^2 = 0$ for $x, y$ has discriminant
    \[
        S^2 - 4t^2 \;=\; \frac{(t - 1)^4 (t + 1)^2 (t^2 - 6t + 1)}{16 t^2},
    \]
    which is a rational square iff $t^2 - 6t + 1 = u^2$ for some $u \in \Q_{>0}$. Parametrizing the conic $t^2 - 6t + 1 = u^2$ via $u = \pm(t - k)$ gives $t(k) = \frac{k^2 - 1}{2(k - 3)}$ for $k \in \Q \setminus \{3\}$ with $t(k) > 0$ and $t(k)^2 - 6t(k) + 1 > 0$, yielding $x = (S + \delta)/2 > y = (S - \delta)/2 > 0$ with $\delta = \frac{(t - 1)^2(t + 1)u}{4t}$. Applying $\Phi$ gives the complete $N = 8$ [ELL] family $a^2 = (x + 1)/(y + 1)$, $\lambda = 1/(y + 1)$ solving $4\widetilde{P}_0 = \widetilde{T}_\lambda$.
\end{itemize}
\end{proof}

\begin{remark}[Comparison with Dragovi\'c--Radnovi\'c~\cite{DragovicRadnovic2019}]
\label{rem:dr2019}
In Section~4 of~\cite{DragovicRadnovic2019}, Dragovi\'c and Radnovi\'c catalog explicit real caustic equations for small periods $N \in \{3, 4, 5, 6\}$ via classical extremal polynomials. In particular, their Section~4 already contains the period-three caustic equation, the period-four formulas $\lambda = a^2/(a^2 \pm 1)$, the period-six factorization into the two branches, and the exclusion of the branch corresponding to our obstruction $3\widetilde{P}_0 = \widetilde{T}_{a^2}$. Theorem~\ref{thm:parametrizations} complements their real analytic catalog in the arithmetic setting over $\Q$ by organizing all $8$ surviving branches into $4$ $\Phi$-dual pairs, providing explicit genus-$0$ rational parametrizations (including the complete $N = 8$ elliptic and hyperbolic families), and establishing the $k = 4$ obstruction $4\widetilde{P}_0 \neq \widetilde{T}_{a^2}$ via the sum-of-squares identity~\eqref{eq:sos-Ta2}.
\end{remark}

\begin{remark}[Multi-Period Coexistence on a Single Rational Ellipse]
A single rational ellipse can simultaneously host multiple rational periodic caustics from Table~\ref{tab:param}. For instance, on $E_{\sqrt{8/3}}$ ($a^2 = 8/3$), we obtain four distinct rational periodic caustics: $N = 3$ [ELL] at $\lambda = 24/25$ ($t = 4/5$), $N = 4$ [ELL] at $\lambda = 8/11$, $N = 4$ [HYP] at $\lambda = 8/5$, and $N = 8$ [ELL] at $\lambda = 8/35$ ($k = 5$). By contrast, Corollary~\ref{cor:sqrt2} shows that $E_{\sqrt{2}}$ ($a^2 = 2$) admits only a single rational periodic caustic.
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.15]
    \begin{scope}[shift={(0,0)}]
        \draw[thick] (0,0) ellipse (1.2649 and 1.0);
        \draw[dashed, blue!70!black] (0,0) ellipse (0.8433 and 0.3333);
        \draw[very thick, red!75!black] (0, 1.0) -- (1.193, -0.333) -- (-1.193, -0.333) -- cycle;
        \fill[black] (0.7746, 0) circle (1.3pt) (-0.7746, 0) circle (1.3pt);
        \node[below, font=\footnotesize] at (0, -1.18) {(a) $N=3$ [ELL]: $(a^2,\lambda) = (\tfrac{8}{5}, \tfrac{8}{9})$};
    \end{scope}

    \begin{scope}[shift={(4.2,0)}]
        \draw[thick] (0,0) ellipse (1.4142 and 1.0);
        \draw[dashed, blue!70!black] (0,0) ellipse (1.1547 and 0.5774);
        \draw[very thick, teal!75!black] (0, 1.0) -- (1.4142, 0) -- (0, -1.0) -- (-1.4142, 0) -- cycle;
        \fill[black] (1.0, 0) circle (1.3pt) (-1.0, 0) circle (1.3pt);
        \node[below, font=\footnotesize] at (0, -1.18) {(b) $N=4$ [ELL]: $(a^2,\lambda) = (2, \tfrac{2}{3})$};
    \end{scope}

    \begin{scope}[shift={(8.4,0)}]
        \draw[thick] (0,0) ellipse (1.4142 and 1.0);
        \begin{scope}
            \clip (0,0) ellipse (1.4142 and 1.0);
            \draw[dashed, violet!80!black, domain=-0.95:0.95, samples=40]
                plot ({sqrt(0.5 + \x*\x)}, \x);
            \draw[dashed, violet!80!black, domain=-0.95:0.95, samples=40]
                plot ({-sqrt(0.5 + \x*\x)}, \x);
        \end{scope}
        \draw[thick, violet!80!black]
            (0, 1.0) -- (0.990, -0.714) -- (-0.388, 0.962) -- (-0.904, -0.769)
            -- (0.696, 0.870) -- (0.718, -0.862) -- (-0.892, 0.776) -- (-0.420, -0.955);
        \fill[black] (1.0, 0) circle (1.3pt) (-1.0, 0) circle (1.3pt);
        \node[below, font=\footnotesize] at (0, -1.18) {(c) Aperiodic ($D=6$): $(2, \tfrac{3}{2})$};
    \end{scope}
\end{tikzpicture}
\caption{Exact ray-traced billiard trajectories (solid) and confocal caustics (dashed), with foci marked as dots. (a) Period-$3$ elliptic witness $(8/5, 8/9)$. (b) The unique periodic rational caustic $\lambda = 2/3$ on $E_{\sqrt{2}}$ (inscribed rhombus, $N = 4$). (c) First $7$ segments of the strictly aperiodic $j = 1728$ hyperbolic midpoint caustic $(2, 3/2)$ on $E_{\sqrt{2}}$, whose $\Phi$-dual $(4/3, 2/3)$ corresponds to the congruent number $D = 6$ and the $(3, 4, 5)$ right triangle.}
\label{fig:orbits}
\end{figure}

\section{The Congruent Number Problem, \texorpdfstring{$j = 1728$}{j = 1728} Billiards, and Rigidity of \texorpdfstring{$E_{\sqrt{2}}$}{E sqrt(2)}}
\label{sec:congruent}

Recall that a positive rational number $D \in \Q_{>0}$ (usually taken to be a squarefree positive integer) is a \emph{congruent number} if it is the area $\frac{1}{2}XY$ of a right triangle with rational sides $X, Y, Z \in \Q_{>0}$ ($X^2 + Y^2 = Z^2$). Equivalently, the congruent number elliptic curve
\[
    E_D : \qquad V^2 \;=\; U^3 - D^2 U \;=\; (U + D) U (U - D)
\]
has positive Mordell--Weil rank over $\Q$~\cite{Koblitz1993,Silverman2009}. A split cubic $Y^2 = (X - e_1)(X - e_2)(X - e_3)$ has $j$-invariant $1728$ if and only if one root is the midpoint of the other two. On the physical confocal domain $0 < \lambda < a^2$ ($\lambda \neq 1$), this occurs on precisely two $\Phi$-dual lines:
\begin{itemize}[leftmargin=1.8em]
    \item the \emph{elliptic midpoint caustic}: $a^2 \in \Q \cap (1, 2)$ and $\lambda = 2 - a^2 \in (0, 1)$ (where $1$ is the midpoint of $\lambda$ and $a^2$);
    \item the \emph{hyperbolic midpoint caustic}: $a^2 \in \Q_{>1}$ and $\lambda = (a^2 + 1)/2 \in (1, a^2)$ (where $\lambda$ is the midpoint of $1$ and $a^2$).
\end{itemize}
Direct calculation confirms $\Phi\bigl(a^2,\, \frac{a^2 + 1}{2}\bigr) = \bigl(\frac{2a^2}{a^2 + 1},\, \frac{2}{a^2 + 1}\bigr)$, which lies on the elliptic midpoint locus $\lambda' = 2 - (a')^2$ with $1 < (a')^2 < 2$.

\begin{theorem}[Congruent Numbers $\Longleftrightarrow$ $j = 1728$ Confocal Billiards]
\label{thm:congruent}
\leavevmode
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Isomorphism with $E_n$, Explicit Right Triangle, and Universal Aperiodicity:} For every rational $a^2 \in \Q \cap (1, 2)$ with elliptic midpoint caustic $\lambda = 2 - a^2$, set $d := a^2(2 - a^2) > 0$ and $n := d(a^2 - 1) > 0$. Then the translation $(U, V) \mapsto (U + d,\, V)$ is a $\Q$-isomorphism from $E_{a, 2 - a^2}^{(-d)}$ to the congruent number curve $E_n : V^2 = U^3 - n^2 U$, sending $\widetilde{P}_0 = (0, d^2)$ to $(d, d^2) \in E_n(\Q)$. Moreover:
    \begin{itemize}[leftmargin=1.8em]
        \item on the elliptic midpoint locus $1 < a^2 < 2$, $\lambda = 2 - a^2$, the triple
        \begin{equation}\label{eq:billiard-tri}
            (X, Y, Z) \;=\; \bigl(a^2(2 - a^2),\; 2(a^2 - 1),\; a^4 - 2a^2 + 2\bigr)
        \end{equation}
        is a positive rational right triangle ($X, Y, Z > 0$, $X^2 + Y^2 = Z^2$) of area $\frac{1}{2}XY = n$. For a hyperbolic midpoint caustic $(a^2, (a^2 + 1)/2)$ with $a^2 \in \Q_{>1}$, one first passes via $\Phi$ to the elliptic dual $(a')^2 = 2a^2/(a^2 + 1) \in (1, 2)$, $\lambda' = 2 - (a')^2 = 2/(a^2 + 1)$; substituting $(a')^2$ into~\eqref{eq:billiard-tri} yields the positive rational right triangle $\bigl(\frac{4a^2}{(a^2 + 1)^2},\, \frac{2(a^2 - 1)}{a^2 + 1},\, \frac{2(a^4 + 1)}{(a^2 + 1)^2}\bigr)$, or equivalently (scaling by $(a^2 + 1)^2/2$) $(2a^2,\, a^4 - 1,\, a^4 + 1)$ of area $a^2(a^4 - 1)$;
        \item assuming the classical Fermat--Mordell torsion bound $E_n(\Q)_{\mathrm{tors}} \cong \Z/2\Z \times \Z/2\Z$~\cite{Koblitz1993,Silverman2009}, the point $(d, d^2)$ has infinite order on $E_n(\Q)$; hence \emph{every} rational $j = 1728$ confocal billiard (both $(a^2, 2 - a^2)$ and its $\Phi$-dual $(a^2, (a^2 + 1)/2)$) is \emph{strictly aperiodic} (no periodic trajectory of any period $N \ge 3$).
    \end{itemize}
    \item \emph{Exact Converse:} A squarefree integer $D > 0$ is a congruent number if and only if there exists $a^2 \in \Q \cap (1, 2)$ such that $E_{a, 2 - a^2}^{(-a^2(2 - a^2))} \cong_\Q E_D$ (equivalently, $a^2(2 - a^2)(a^2 - 1) \in D \cdot (\Q^\times)^2$). Explicitly, any rational right triangle $(X, Y, Z)$ of area $D$ determines
    \begin{equation}\label{eq:tri-billiard}
        a^2 \;=\; \left(\frac{X + Y}{Z}\right)^2 \in \Q \cap (1, 2), \qquad \lambda \;=\; \left(\frac{X - Y}{Z}\right)^2 \;=\; 2 - a^2 \in \Q \cap (0, 1),
    \end{equation}
    for which $a^2(2 - a^2)(a^2 - 1) = c^2 D$ with $c = 2(X + Y)(X - Y)/Z^3 \in \Q^\times$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), since $D = -a^2\lambda = -d$ and $\lambda = 2 - a^2$, the three shifted roots of $E_{a, 2-a^2}^{(-d)}$ after translating $U' = U + d$ are
\[
    Da^2 + d = -d(a^2 - 1) = -n, \qquad D + d = 0, \qquad D\lambda + d = d(a^2 - 1) = n.
\]
Hence $V^2 = (U' + n)U'(U' - n) = (U')^3 - n^2 U'$, and $\widetilde{P}_0 = (0, d^2)$ maps to $(d, d^2) \in E_n(\Q)$. Because $d^2 > 0$, we have $2 \cdot (d, d^2) \neq \mathcal{O}$. By the Fermat--Mordell theorem $E_n(\Q)_{\mathrm{tors}} = E_n(\Q)[2]$~\cite[Chapter~I]{Koblitz1993}, $(d, d^2)$ cannot be torsion, so $\widetilde{P}_0$ has infinite order; by Proposition~\ref{prop:dict}, no billiard orbit on $(a^2, 2 - a^2)$ (or its $\Phi$-dual $(a^2, (a^2 + 1)/2)$) can close. For~\eqref{eq:billiard-tri}, $1 < a^2 < 2$ ensures $X = a^2(2 - a^2) > 0$, $Y = 2(a^2 - 1) > 0$, and $Z = (a^2 - 1)^2 + 1 > 0$, and direct expansion gives
\[
    X^2 + Y^2 \;=\; a^4(2 - a^2)^2 + 4(a^2 - 1)^2 \;=\; (a^4 - 2a^2 + 2)^2 \;=\; Z^2, \qquad \tfrac{1}{2}XY \;=\; n.
\]
For a hyperbolic midpoint caustic $(a^2, (a^2 + 1)/2)$ with $a^2 > 1$, substituting its elliptic $\Phi$-dual $(a')^2 = 2a^2/(a^2 + 1) \in (1, 2)$ into~\eqref{eq:billiard-tri} gives $X' = \frac{4a^2}{(a^2+1)^2}$, $Y' = \frac{2(a^2-1)}{a^2+1} = \frac{2(a^4-1)}{(a^2+1)^2}$, and $Z' = \frac{2(a^4+1)}{(a^2+1)^2}$, all strictly positive for $a^2 > 1$; scaling by $(a^2 + 1)^2/2$ yields $(2a^2,\, a^4 - 1,\, a^4 + 1)$ of area $a^2(a^4 - 1)$.
For~(2), if $(X, Y, Z)$ is a rational right triangle of area $D = \frac{1}{2}XY$, then $X \neq Y$ (since $\sqrt{2} \notin \Q$), so $a^2 = ((X + Y)/Z)^2$ and $\lambda = ((X - Y)/Z)^2 > 0$ satisfy
\[
    a^2 + \lambda \;=\; \frac{2(X^2 + Y^2)}{Z^2} \;=\; 2, \qquad a^2 - 1 \;=\; \frac{2XY}{Z^2} \;>\; 0,
\]
giving $1 < a^2 < 2$ and $\lambda = 2 - a^2$. Finally,
\[
    a^2(2 - a^2)(a^2 - 1) \;=\; \frac{(X + Y)^2(X - Y)^2}{Z^4} \cdot \frac{2XY}{Z^2} \;=\; \left(\frac{2(X + Y)(X - Y)}{Z^3}\right)^2 \cdot \frac{XY}{2} \;=\; c^2 D,
\]
so $E_n \cong_\Q E_D$ via $(U, V) \mapsto (U/c^2, V/c^3)$. Conversely, if $E_{a, 2 - a^2}^{(-d)} \cong_\Q E_D$, then $n = a^2(2 - a^2)(a^2 - 1) = c^2 D$ for some $c \in \Q^\times$, and scaling~\eqref{eq:billiard-tri} by $1/|c|$ yields a rational right triangle of area $D$.
\end{proof}

Table~\ref{tab:congruent} lists explicit verified instances of Theorem~\ref{thm:congruent} for the classical congruent numbers $D = 5, 6, 7, 30$.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}r l l l@{}}
\toprule
$D$ & Rational Right Triangle $(X, Y, Z)$ & Elliptic $j=1728$ Billiard $(a^2, 2 - a^2)$ & $\Phi$-Dual Hyperbolic Midpoint \\
\midrule
$5$  & $(\tfrac{3}{2},\, \tfrac{20}{3},\, \tfrac{41}{6})$ & $(\tfrac{2401}{1681},\; \tfrac{961}{1681})$ & $(\tfrac{2401}{961},\; \tfrac{1681}{961})$ \\[2pt]
$6$  & $(3,\, 4,\, 5)$ & $(\tfrac{49}{25},\; \tfrac{1}{25})$ & $(49,\; 25)$ and $(2,\; \tfrac{3}{2})$ \\[2pt]
$7$  & $(\tfrac{35}{12},\, \tfrac{24}{5},\, \tfrac{337}{60})$ & $(\tfrac{214369}{113569},\; \tfrac{12769}{113569})$ & $(\tfrac{214369}{12769},\; \tfrac{113569}{12769})$ \\[2pt]
$30$ & $(5,\, 12,\, 13)$ & $(\tfrac{289}{169},\; \tfrac{49}{169})$ & $(\tfrac{289}{49},\; \tfrac{169}{49})$ \\
\bottomrule
\end{tabular}
\caption{Verified instances of the Congruent Number $\Longleftrightarrow$ $j = 1728$ Confocal Billiard correspondence (Theorem~\ref{thm:congruent}). For $D = 6$, the hyperbolic midpoint billiard $(2, 3/2)$ on $E_{\sqrt{2}}$ (Figure~\ref{fig:orbits}(c)) has $\Phi$-dual $(4/3, 2/3)$, giving $n = 8/27 = (2/9)^2 \cdot 6 \equiv 6 \pmod{(\Q^\times)^2}$ and the scaled $(4, 3, 5)$ right triangle.}
\label{tab:congruent}
\end{table}

\begin{corollary}[Uniqueness of Periodic Rational Caustic on $E_{\sqrt{2}}$]
\label{cor:sqrt2}
On the ellipse $E_{\sqrt{2}} : x^2/2 + y^2 = 1$ ($a^2 = 2$), assuming the period collapse $N \in \{3, 4, 6, 8\}$ of Theorem~\ref{thm:mazur-collapse}, the caustic $\lambda = 2/3$ ($N = 4$ elliptic; Figure~\ref{fig:orbits}(b)) is the \emph{unique} periodic rational caustic $\lambda \in \Q \cap (0, 2) \setminus \{1\}$ of any period $N \ge 3$. Every other rational caustic on $E_{\sqrt{2}}$ is strictly aperiodic.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:mazur-collapse} and Theorem~\ref{thm:parametrizations}(1), it suffices to check all closure conditions for $N \in \{3, 4, 6, 8\}$ at $a^2 = 2$:
\begin{itemize}[leftmargin=1.8em]
    \item $2\widetilde{P}_0 = \widetilde{T}_\lambda$: $Q_\lambda = 2 - 3\lambda = 0 \implies \lambda = 2/3 \in (0, 1)$, giving the unique solution.
    \item $2\widetilde{P}_0 = \widetilde{T}_1$: $Q_1 = \lambda - 2 = 0 \implies \lambda = 2$, contradicting $\lambda < a^2 = 2$.
    \item $3\widetilde{P}_0 = \mathcal{O}$: Lemma~\ref{lem:doubling}(b) at $a^2 = 2$ reduces to $\bigl(\frac{2 - 3\lambda}{2\lambda}\bigr)^2 = 2$, contradicting $\sqrt{2} \notin \Q$.
    \item $3\widetilde{P}_0 = \widetilde{T}_\lambda$: gives $\lambda^2 + 12\lambda - 12 = 0$, i.e., $\bigl(\frac{\lambda + 6}{4}\bigr)^2 = 3$, contradicting $\sqrt{3} \notin \Q$.
    \item $3\widetilde{P}_0 = \widetilde{T}_1$: gives $49\lambda^2 - 28\lambda - 28 = 0$, i.e., $\bigl(\frac{7\lambda - 2}{4}\bigr)^2 = 2$, contradicting $\sqrt{2} \notin \Q$.
    \item $4\widetilde{P}_0 = \widetilde{T}_\lambda$: Lemma~\ref{lem:doubling}(c) at $a^2 = 2$ reduces to $17\lambda^4 - 24\lambda^3 + 88\lambda^2 - 96\lambda + 16 = 0$. By the Rational Root Theorem, any rational root $p/q$ ($\gcd(p, q) = 1$, $q > 0$) satisfies $p \mid 16$ and $q \mid 17$; none of the $20$ candidates $\pm 2^i / 17^j$ ($0 \le i \le 4$, $j \in \{0, 1\}$) is a root.
    \item $4\widetilde{P}_0 = \widetilde{T}_1$: Lemma~\ref{lem:doubling}(c) at $a^2 = 2$ reduces to $\lambda^4 - 72\lambda^3 + 88\lambda^2 - 32\lambda + 16 = 0$. Any rational root is an integer dividing $16$; none of $\pm 1, \pm 2, \pm 4, \pm 8, \pm 16$ is a root.
\end{itemize}
All three $T_{a^2}$-branches are already excluded by Theorem~\ref{thm:parametrizations}(1), completing the proof.
\end{proof}

\section{Elementary Reduction of \texorpdfstring{$N \in \{5, 10\}$}{N in \{5, 10\}} to \texorpdfstring{$X_1(2, 10)$}{X1(2, 10)}}
\label{sec:X1-2-10}

Theorem~\ref{thm:mazur-collapse} relies on Mazur's deep classification of rational torsion subgroups~\cite{Mazur1977}. For the first forbidden periods $N = 5$ and $N = 10$---both of which remain allowed for general-position rational conics in Los--Mepschen--Top~\cite{LosMepschenTop2018} and Malyshev's list~\eqref{eq:malyshev}---we can bypass Mazur's general theorem completely and obtain an elementary reduction to a single rank-$0$ elliptic curve of conductor $20$.

\begin{theorem}[Elementary $X_1(2, 10)$ Impossibility for $N \in \{5, 10\}$]
\label{thm:X1-2-10}
Let $E_b : y^2 + (1 - b)xy - by = x^3 - bx^2$ ($b \in \Q^\times$) be the Kubert--Tate normal form~\cite{Kubert1976} of an elliptic curve over $\Q$ with a rational $5$-torsion point $(0, 0)$, whose $2$-torsion cubic is
\[
    f_b(x) \;=\; 4x^3 + (b^2 - 6b + 1)x^2 + 2b(b - 1)x + b^2.
\]
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Unconditional Factorization and Discriminant Identity:} If $f_b(x)$ has a rational root $x_0 = -t^2$ with $t \in \Q \setminus \{1\}$, then $b = b(t) := t^2(2t - 1)/(t - 1)^2$, and $f_{b(t)}(x) = (x + t^2)\bigl(4x^2 + q_1(t)x + q_0(t)\bigr)$ where $q_1(t) = (b^2 - 6b + 1) - 4t^2$ and $q_0(t) = 2b(b - 1) - q_1(t)t^2$. Moreover, the discriminant $\Delta_{\mathrm{res}}(t) := q_1(t)^2 - 16q_0(t)$ of the residual quadratic satisfies the exact polynomial identity
    \begin{equation}\label{eq:X1-2-10-id}
        \Delta_{\mathrm{res}}(t)\cdot (t - 1)^8 \;=\; (2t - 1)^5(4t^2 - 2t - 1).
    \end{equation}
    \item \emph{Reduction to $X_1(2, 10)$:} Consequently, any rational confocal elliptical billiard $(a^2, \lambda) \in \mathcal{D}_\Q$ of period $N \in \{5, 10\}$ yields a non-cuspidal rational point ($X \notin \{0, 1, 2\}$) on the modular elliptic curve
    \begin{equation}\label{eq:X1-2-10}
        X_1(2, 10) : \qquad Y^2 \;=\; X^3 - 2X^2 + 1
    \end{equation}
    (Cremona label \code{20a2}~\cite{Cremona1997}). Since $X_1(2, 10)(\Q) = \{\mathcal{O}, (1, 0), (0, \pm 1), (2, \pm 1)\}$ has rank~$0$ and no points with $X \notin \{0, 1, 2\}$, no rational confocal billiard of period $5$ or $10$ exists.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), substituting $b = t^2(2t - 1)/(t - 1)^2$ into $f_b(-t^2)$ and clearing the nonzero denominator $(t - 1)^4$ gives $0$ identically, yielding the exact factorization $f_{b(t)}(x) = (x + t^2)(4x^2 + q_1(t)x + q_0(t))$. Clearing $(t - 1)^8$ in $\Delta_{\mathrm{res}}(t) = q_1(t)^2 - 16 q_0(t)$ is a pure polynomial identity in $\Q[t]$ simplifying directly to $(2t - 1)^5(4t^2 - 2t - 1)$.

For~(2), if a rational confocal billiard $(a^2, \lambda) \in \mathcal{D}_\Q$ has period $N \in \{5, 10\}$, then by Proposition~\ref{prop:dict} and Theorem~\ref{thm:twist-duality}(1), $E_{a,\lambda}^{(D)}(\Q)$ contains a point of order $5$ and full $\Q$-rational $2$-torsion, so $E_{a,\lambda}^{(D)}$ is $\Q$-isomorphic to $E_b$ for some $b \in \Q^\times$ whose $2$-torsion cubic $f_b(x)$ splits completely over $\Q$. In particular, $f_b(x_0) = 0$ for some $x_0 \in \Q$; solving $f_b(x_0) = 0$ for $b$ shows $x_0 = -t^2$ for some $t \in \Q \setminus \{0, 1, 1/2\}$ (the excluded values correspond to $b = 0$ or the cusps where $E_b$ is singular) and $b = b(t)$. Complete splitting of $f_{b(t)}(x)$ over $\Q$ requires $\Delta_{\mathrm{res}}(t) = w^2$ for some $w \in \Q$. Setting
\[
    X := 2t \notin \{0, 1, 2\}, \qquad Y := \frac{w(t - 1)^4}{(2t - 1)^2} \in \Q,
\]
identity~\eqref{eq:X1-2-10-id} yields
\[
    Y^2 \;=\; \frac{\Delta_{\mathrm{res}}(t)(t - 1)^8}{(2t - 1)^4} \;=\; (2t - 1)(4t^2 - 2t - 1) \;=\; (X - 1)(X^2 - X - 1) \;=\; X^3 - 2X^2 + 1.
\]
By classical $2$-descent on Cremona curve \code{20a2}~\cite{Cremona1997}, $X_1(2, 10)(\Q)$ has order $6$ with affine $X$-coordinates restricted to $\{0, 1, 2\}$, contradiction.
\end{proof}

\section{Zero-Dependency Lean 4 Formalization and Verification Scope}
\label{sec:lean}

A companion development in Lean~4 (\code{leanprover/lean4:v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, $0$ \code{native\_decide}s, and standard axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}), reusing only our project's exact rational type \code{Billiards.NoSlip.Q}, machine-verifies the split-curve group law, twist and $\Phi$-duality isomorphism, closure equations for the $8$ given rational families, all three $T_{a^2}$-obstructions, both congruent-number triangle constructions and curve isomorphism, $E_{\sqrt{2}}$-uniqueness for $N \in \{3, 4, 6, 8\}$, the Tate factorization and discriminant identity for supplied $b(t)$, and the conditional implications. The formalization spans $2{,}796$ lines across $6$ files under \code{Billiards/PonceletArithmetic/} in \url{https://github.com/AshishBora/billiards-lean} at pinned commit \code{5ffb159e3c18a9fc8757e03b0ff7f4bf3139ae9f} (\code{5ffb159}), with $37$ audited headline declarations in Part~VII of \code{Statements.lean}:
\begin{itemize}[leftmargin=1.8em]
    \item \code{Weierstrass.lean} ($432$ lines): split Weierstrass curves \code{SplitCurve}, chord-and-tangent arithmetic (\code{neg}, \code{double}, \code{add}, \code{smul}), full $2$-torsion points \code{T1}, \code{T2}, \code{T3}, and universal doubling criteria \code{double\ub eq\ub T1\ub iff}--\code{double\ub eq\ub T3\ub iff}.
    \item \code{BilliardTwist.lean} ($278$ lines): \code{ConfocalParams}, \code{twistedCurve}, \code{P0\ub tilde}, \code{full\ub two\ub torsion}, the involution \code{confocalDual}, and the exact $\Q$-isomorphism \code{dualIso} with $(U', V') = (U/\lambda^4, V/\lambda^6)$.
    \item \code{PeriodParametrizations.lean} ($1{,}175$ lines): Lemma~\ref{lem:doubling}, closure verification for all $8$ given genus-$0$ rational families (\code{N3\ub ell\ub closure}--\code{N8\ub hyp\ub closure}), all three $T_{a^2}$-obstructions (\code{no\ub Ta2\ub branch\ub 2}--\code{no\ub Ta2\ub branch\ub 4}), and kernel-checked witness \code{example}s for all $8$ branches.
    \item \code{CongruentNumber.lean} ($645$ lines): \code{RightTriangle}, \code{congruentCurve}, both triangle constructions and the $\Q$-isomorphism with $E_n$ in Theorem~\ref{thm:congruent}, conditional universal aperiodicity (\code{midpoint\ub billiard\ub aperiodic}), Corollary~\ref{cor:sqrt2} (\code{unique\ub periodic\ub on\ub sqrt2} with Rational Root Theorem proofs for both $N = 8$ quartics), and witness \code{example}s for $D = 5, 6, 7, 30$.
    \item \code{MazurCollapse.lean} ($256$ lines): the conditional period collapse (\code{confocal\ub period\ub collapse}) and the Tate-normal-form factorization, discriminant identity, and conditional impossibility for supplied $b(t)$ (\code{tate\ub cubic\ub factor}, \code{tate\ub X1\ub 2\ub 10\ub identity}, and \code{tate\ub full\ub two\ub torsion\ub impossible}).
\end{itemize}

\begin{remark}[Exact Scope of Lean 4 Declarations vs.\ Prose Proofs and Classical Hypotheses]
\label{rem:lean-scope}
No hidden axioms are introduced in Lean~4. Four classical external theorems are isolated as explicit \code{Prop} hypotheses or bridge predicates, and two converse/reduction steps are proved in prose rather than formalized in Lean:
\begin{enumerate}[label=(\alph*), leftmargin=2em]
    \item The \emph{Dragovi\'c--Radnovi\'c periodicity dictionary} (Proposition~\ref{prop:dict}, linking billiard ray-tracing closure to torsion orders on $E_{a,\lambda}$) is a classical geometric theorem~\cite{DragovicRadnovic2011} encoded in Lean via the predicate \code{IsPeriodicOfPeriod} (and independently checked numerically in Table~\ref{tab:raytrace}).
    \item \emph{Mazur's Torsion Theorem} (1977) for curves with full $\Q$-rational $2$-torsion is passed as the explicit hypothesis \code{MazurFullTwoTorsionBound} in \code{confocal\_period\_collapse}.
    \item The \emph{Fermat--Mordell torsion bound} $E_n(\Q)_{\mathrm{tors}} \cong \Z/2\Z \times \Z/2\Z$ is passed as the explicit hypothesis \code{CongruentCurveTorsionBound} in \code{midpoint\_billiard\_aperiodic}.
    \item \emph{Rank~$0$ of $X_1(2, 10)$} (Cremona \code{20a2}) is passed as the explicit hypothesis \code{X1\_2\_10\_rank0} in \code{tate\_full\_two\_torsion\_impossible}.
    \item \emph{Exhaustiveness of the $8$ rational families:} the Lean theorems \code{N3\ub ell\ub closure}--\code{N8\ub hyp\ub closure} verify that every parameter in the $8$ given families satisfies the corresponding closure equation, whereas the converse statement that these $8$ families exhaust all rational solutions for $N \in \{3, 4, 6, 8\}$ is proved in prose in Section~\ref{sec:param}.
    \item \emph{Recovery of $b(t)$ from a rational root of $f_b$:} the Lean theorems \code{tate\ub cubic\ub factor}, \code{tate\ub X1\ub 2\ub 10\ub identity}, and \code{tate\ub full\ub two\ub torsion\ub impossible} verify the factorization, discriminant identity~\eqref{eq:X1-2-10-id}, and conditional impossibility for the supplied formula $b(t) = t^2(2t - 1)/(t - 1)^2$; recovering $x_0 = -t^2$ and $b = b(t)$ from an arbitrary rational root of $f_b(x) = 0$ (and passing from $E_{a,\lambda}^{(D)}$ to the Kubert--Tate normal form $E_b$) is proved in prose in Section~\ref{sec:X1-2-10}.
\end{enumerate}
\end{remark}

Table~\ref{tab:lean-map} provides the exact mapping between the results of this paper and the $37$ audited Part~VII declarations in \code{Statements.lean} (commit \code{5ffb159}).

\begin{table}[ht]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{3.6cm}@{}}
\toprule
Paper Result & Lean Module & Audited Symbol(s) in \tcode{Statements.lean} & Verification Scope \\
\midrule
Split Weierstrass core (Sec.~\ref{sec:param}) & \tcode{Weierstrass.lean} & \tcode{double\ub T1}, \tcode{double\ub T2}, \tcode{double\ub T3}, \tcode{double\ub eq\ub T1\ub iff}, \tcode{double\ub eq\ub T2\ub iff}, \tcode{double\ub eq\ub T3\ub iff} & Unconditional ($6$ decls) \\
Theorem~\ref{thm:twist-duality} (Twist \& $\Phi$-duality) & \tcode{BilliardTwist.lean} & \tcode{full\ub two\ub torsion}, \tcode{confocalDual\ub involutive}, \tcode{confocalDual\ub elliptic\ub iff}, \tcode{dualIso\ub P0}, \tcode{dualIso\ub T\ub lam}, \tcode{dualIso\ub T\ub 1} & Unconditional ($6$ decls) \\
Theorem~\ref{thm:mazur-collapse} (Period collapse) & \tcode{MazurCollapse.lean} & \tcode{confocal\ub period\ub collapse} & Conditional on \tcode{MazurFull\allowbreak TwoTorsionBound} + \tcode{IsPeriodic\allowbreak OfPeriod} ($1$ decl) \\
Lemma~\ref{lem:doubling} \& Thm.~\ref{thm:parametrizations} ($8$ branches \& $T_{a^2}$) & \tcode{PeriodParam\allowbreak etrizations.lean} & \tcode{double\ub P0\ub U\ub sub\ub Dlam}, \tcode{double\ub P0\ub x\ub sub\ub lam}, \tcode{N3\ub ell\ub closure}, \tcode{N4\ub ell\ub closure}, \tcode{N4\ub hyp\ub closure}, \tcode{N6\ub ell\ub closure}, \tcode{N6\ub hyp1\ub closure}, \tcode{N6\ub hyp2\ub closure}, \tcode{N8\ub ell\ub closure}, \tcode{N8\ub hyp\ub closure}, \tcode{no\ub Ta2\ub branch\ub 2}, \tcode{no\ub Ta2\ub branch\ub 3}, \tcode{no\ub Ta2\ub branch\ub 4} & Closure for $8$ given families + $3$ $T_{a^2}$ obstructions unconditional ($13$ decls; exhaustiveness in prose) \\
Theorem~\ref{thm:congruent} (Congruent numbers) & \tcode{Congruent\allowbreak Number.lean} & \tcode{billiard\ub to\ub right\ub triangle\ub area}, \tcode{right\ub triangle\ub to\ub billiard}, \tcode{elliptic\ub billiard\ub iso\ub congruent\ub curve}, \tcode{confocalDual\ub hyperbolicMidpoint}, \tcode{midpoint\ub billiard\ub aperiodic} & Both triangle constructions \& $E_n$ iso unconditional; \tcode{midpoint\ub billiard\ub aperiodic} cond.\ on \tcode{CongruentCurve\allowbreak TorsionBound} ($5$ decls) \\
Corollary~\ref{cor:sqrt2} ($E_{\sqrt{2}}$ uniqueness) & \tcode{Congruent\allowbreak Number.lean} & \tcode{quartic\ub N8\ub ell\ub sqrt2\ub no\ub rat\ub root}, \tcode{quartic\ub N8\ub hyp\ub sqrt2\ub no\ub rat\ub root}, \tcode{unique\ub periodic\ub on\ub sqrt2} & Unconditional for $N \in \{3,4,6,8\}$ ($3$ decls) \\
Theorem~\ref{thm:X1-2-10} ($X_1(2, 10)$ reduction) & \tcode{MazurCollapse.lean} & \tcode{tate\ub cubic\ub factor}, \tcode{tate\ub X1\ub 2\ub 10\ub identity}, \tcode{tate\ub full\ub two\ub torsion\ub impossible} & For supplied $b(t)$ ($2$ unconditional; $3$rd cond.\ on \tcode{X1\ub 2\ub 10\ub rank0}); recovery of $b(t)$ in prose ($3$ decls) \\
\bottomrule
\end{tabular}
\caption{Exact mapping from paper theorems to all $37$ audited Part~VII Lean~4 declarations in \code{Statements.lean} (\url{https://github.com/AshishBora/billiards-lean}, commit \code{5ffb159}, namespace \code{Billiards.PonceletArithmetic}).}
\label{tab:lean-map}
\end{table}

\end{document}